\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{microtype}
\usepackage{hyperref}

\definecolor{inkblue}{HTML}{174F77}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={A depth gap for ReLU tangent kernels on spherical arcs},
  pdfauthor={Jesse Silver}}
\newtheorem*{theorem}{Theorem}
\newcommand{\ReLU}{ReLU}
\newcommand{\cost}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\title[A depth gap on spherical arcs]{A depth gap for \ReLU{} tangent kernels on spherical arcs}
\author{Jesse Silver}

\begin{document}
\begin{abstract}
We construct pairs of antipodal arcs in $S^3$ with uniformly bounded length
and geodesic curvature whose minimum angle $\Delta$ tends to zero.
Four points on one arc sum to zero, ruling out a unit-margin separator
in the reproducing kernel Hilbert space of the depth-two homogeneous ReLU
neural tangent kernel. At depth three an explicit cubic separates the arcs
with unit margin and norm at most $16\pi^2/\Delta$.
\end{abstract}
\maketitle

Let one circle turn twice as fast as another. In $\C^2=\R^4$, take
\begin{equation}\label{eq:arcs}
  p_\pm(t)=\pm(ae^{it},be^{2it}),\qquad
  0\le t\le 3\pi/2,\qquad 0<b\le 1/3,\quad a=\sqrt{1-b^2}.
\end{equation}
A half-turn reverses only the first coordinate, bringing the two arcs close.
Squaring the first coordinate matches the phase of the second on the
positive arc and gives the opposite phase on the negative arc. Thus the cubic
\[
  g(z,w)=\operatorname{Re}(z^2\overline w)
  \qquad\text{satisfies}\qquad g(p_\pm(t))=\pm a^2b .
\]

Wang, Buchanan, Gilboa and Wright~\cite[Sec.~5]{WBGW} ask whether depth two
suffices for efficient separation of low-dimensional data by neural tangent
kernels. We study unit-margin separation on the full sphere. Their
two-curve model~\cite[Appendix C.1]{WBGW} requires closed curves with all
pairwise angles at most $\pi/2$, so it excludes our antipodal pairs.

A curve in $S^{d-1}\subset\R^d$ is parametrized by a smooth map
$\gamma\colon\R\to\R^d$ taking values on the sphere at unit speed on
$[0,l]$, $l>0$. It is injective there, or $l$-periodic and injective on
$[0,l)$. For a disjoint pair $P=(M_+,M_-)$ of such images, let $\ell$ be
the total length, $\kappa$ the maximum of $\|\gamma''+\gamma\|$ over both
intervals and $\Delta>0$ the minimum of $\arccos\langle x,y\rangle$ over
$M_+\times M_-$.

For $L\in\mathbb N=\{0,1,\ldots\}$ and $f\colon S^{d-1}\to\R$ on the
entire sphere, let $\|f\|_L$ denote the reproducing kernel Hilbert space
(RKHS) norm for the depth-$L$ homogeneous ReLU neural tangent kernel
$\Theta_L$, with value $\infty$ outside the space. Set
\[
  \cost_L(P)=\inf\{\|f\|_L : f\ge 1\ \text{on } M_+,\quad
                                  f\le -1\ \text{on } M_-\}.
\]

\begin{theorem}
For every $0<b\le 1/3$, the arcs \eqref{eq:arcs} form a disjoint simple
pair $P(b)$ in $S^3$ with
\[
  \ell\le 16\pi,\qquad 0\le\kappa\le 10,\qquad
  0<\Delta=\arccos(1-2b^2)\le\pi b .
\]
Their costs satisfy
\[
  \cost_2(P(b))=\infty,\qquad
  0<\cost_3(P(b))\le \left\|\frac{g}{a^2b}\right\|_3
     \le \frac{8\pi}{a^2b}\le\frac{16\pi}{b}\le\frac{16\pi^2}{\Delta}.
\]
\end{theorem}

Put $H=1+\Delta^{-1}+\kappa$ and $R=H+\ell$.
For $P_n=P(1/(n+3))$, $n=0,1,\ldots$, we have $\Delta_n\to0$ and
$\ell_n,\kappa_n\le 16\pi+10$. Since $H\ge1$ and $R\ge\Delta^{-1}$,
the same $A=3+16\pi^2$ and $m=1$ give
\[
  2\le L_n=3\le A H_n^m,\qquad 0<\cost_{L_n}(P_n)\le A R_n^m .
\]
For every $C>0$ and integer $k\ge0$, the finite product
$C\Delta_n^{-k}\cost_{L_n}(P_n)$ is strictly less than $\cost_2(P_n)$
for every $n$. Already $P_0$ rules out any bound
$\cost_2(P)\le C R^k\cost_L(P)$ uniform over dimensions, pairs and
$2\le L\le A H^m$ for the budget $A=3$, $m=0$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\linewidth]{figures/fig1.pdf}
  \caption{At $b=1/3$ and $a=\sqrt{8}/3$, the dots mark $t=j\pi/2$ for
    $j=0,1,2,3$ on both arcs in stereographic projection. The dashed geodesic
    from $p_+(0)$ to $p_-(\pi)$ realizes $\Delta=\arccos(7/9)$.}
  \label{fig:fig1}
\end{figure}

\begin{proof}
The arcs lie on $S^3$ since $a^2+b^2=1$. Their first coordinates determine
$t$ on the given interval, and the opposite values of $g$ ensure disjointness.
Both have constant speed $v=\sqrt{a^2+4b^2}\in[1,2]$, so
$\gamma_\pm(s)=p_\pm(s/v)$ are smooth unit-speed parametrizations on
$[0,3\pi v/2]$. Thus $\ell=3\pi v\le16\pi$. Twice differentiating gives
the same constant squared curvature on both arcs,
\[
  \|\gamma_\pm''+\gamma_\pm\|^2
  =a^2(1-v^{-2})^2+b^2(1-4v^{-2})^2.
\]
Using $v^4\ge1$ and $a^2+b^2=1$, then the triangle inequality, we get
\[
  \|\gamma_\pm''\|^2=\frac{a^2+16b^2}{v^4}\le16,\qquad
  \|\gamma_\pm''+\gamma_\pm\|\le4+1\le10.
\]

The closest points occur half a turn apart, as in Figure~\ref{fig:fig1}.
Indeed, writing $c=\cos(s-t)$ and using the real inner product gives
\[
  1-2b^2-\langle p_+(s),p_-(t)\rangle
  =(1+c)\bigl(a^2-2b^2(1-c)\bigr)\ge0 ,
\]
since $a^2-4b^2=1-5b^2>0$. Equality at $(s,t)=(0,\pi)$ gives the stated
minimum angle. Since $0<1-2b^2<1$, we have $0<\Delta<\pi/2$.
Concavity of sine on $[0,\pi/2]$ gives
\[
  \frac{2\Delta}{\pi}\le\sin\Delta
  =\sqrt{1-(1-2b^2)^2}\le2b.
\]

\medskip
\noindent\textit{The kernels.}
We use the variance-preserving scaling with all weights trained
\cite[(4), (7)]{BB}. Write $T(x,y)=\langle x,y\rangle$ and put
\[
  D(u)=\frac12+\frac{\arcsin u}{\pi},\qquad
  Q(u)=\frac{\sqrt{1-u^2}}{\pi}+uD(u) \qquad(-1\le u\le1).
\]
Counting the linear readout in the depth, start from $(T,T)$ and apply
$(q,\theta)\mapsto(Q(q),Q(q)+\theta D(q))$ entrywise $\max(L-1,0)$ times.
The second component is $\Theta_L$, so $\Theta_0=\Theta_1=T$.

Write $K\succeq F$ if $K-F$ is positive semidefinite on every finite list
of sphere points. For $r\ge0$ the RKHS ball is given by
\begin{equation}\label{eq:ball}
  \|f\|_L\le r\quad\Longleftrightarrow\quad
  f\otimes f\preceq r^2\Theta_L,\qquad (f\otimes f)(x,y)=f(x)f(y).
\end{equation}
Indeed, the right side says exactly that
$\sum_i c_i\Theta_L(\cdot,x_i)\mapsto\sum_i c_i f(x_i)$ is well defined
with norm at most $r$. Its Riesz representative on the completion equals
$f$ by evaluation, and the converse follows by Cauchy--Schwarz.

\medskip
\noindent\textit{Depth two.}
The four points $x_j=p_+(j\pi/2)$, $0\le j\le3$, sum to zero since
$\sum_j i^j=\sum_j(-1)^j=0$. As $D(u)+D(-u)=1$ and
$\Theta_2=Q(T)+TD(T)$, we get
\[
 S_2(x)=2\Big\langle x,\sum_{j=0}^3 x_j\Big\rangle=0,\qquad
 S_L(x)=\sum_{j=0}^3\bigl[\Theta_L(x,x_j)-\Theta_L(x,-x_j)\bigr].
\]
On $z=(x_0,\ldots,x_3,-x_0,\ldots,-x_3)$ take
$w=(1,1,1,1,-1,-1,-1,-1)^\top$. Then $\Theta_2[z]w=(S_2(z_i))_i=0$,
where $\Theta_2[z]$ is the Gram matrix on $z$. For any separator $f$,
the vector $y=(f(z_i))_i$ satisfies $B=w^\top y=\sum_j(f(x_j)-f(-x_j))\ge8$.
If $\|f\|_2\le r<\infty$, then \eqref{eq:ball} gives
\[
  0\le w^\top(r^2\Theta_2[z]-yy^\top)w=-B^2<0.
\]
Thus every separator has infinite extended norm at depth two.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\linewidth]{figures/fig2.pdf}
  \caption{The kernels as functions of angle and their signed sums along
    the arcs at $b=1/3$. Here $S_2$ vanishes identically. The dashed lines
    give $f(p_\pm(t))=\pm1$ for $f=27g/8$, with $\|f\|_3\le27\pi$.}
  \label{fig:fig2}
\end{figure}

\medskip
\noindent\textit{Depth three.}
Figure~\ref{fig:fig2} compares the signed sums with the cubic separator
$f=g/(a^2b)$. To bound its norm, we extract a cubic term from the kernel
in the positive semidefinite order. We apply scalar functions and powers
entrywise and write $\circ$ for the entrywise product.

For $K\succeq0$ with entries in $[-1,1]$, we have
\begin{equation}\label{eq:positive}
  D(K)\succeq K/\pi,\qquad Q(K)\succeq K/2 .
\end{equation}
For $|u|<1$ the binomial series gives
\[
  h(u)=(1-u^2)^{-1/2}-1
  =\sum_{n\ge1}\binom{n-1/2}{n}u^{2n}.
\]
The coefficients are positive. By the Schur product theorem each even
power of a positive semidefinite matrix is positive semidefinite.
Taking limits in finite quadratic forms gives $h(K)\succeq0$ whenever
all entries of $K$ lie in $(-1,1)$.

Suppose $\phi$ is continuous on $[-1,1]$, $\phi(0)\ge0$, and
$\phi'$ preserves positive semidefiniteness on $(-1,1)$.
For $0<r<1$, $rK\succeq0$ has entries in $(-1,1)$. Thus for any
finite coefficient vector $c$, the Schur product theorem gives
\[
  F(r)=c^\top\phi(rK)c,\qquad
  F'(r)=c^\top\bigl(\phi'(rK)\circ K\bigr)c\ge0
  \quad(0<r<1).
\]
Continuity at both endpoints gives $F(1)\ge F(0)=\phi(0)(\sum_i c_i)^2\ge0$.
First take $\phi(u)=\arcsin u-u$, with derivative $h$ and $\phi(0)=0$.
Thus $\arcsin K-K\succeq0$, giving the first inequality in
\eqref{eq:positive} by scaling by $1/\pi$ and adding the constant
matrix with entries $1/2$. Next take $\phi(u)=Q(u)-u/2$.
Here $\phi(0)=1/\pi$ and $Q'=D$ on $(-1,1)$, so
$\phi'(u)=\arcsin(u)/\pi$. Since $\arcsin K\succeq K\succeq0$,
this gives the second inequality.

As $Q(-1)=0$, $Q(1)=1$ and $Q'\ge0$ in the interior,
\eqref{eq:positive} applies to the Gram kernel $T$ and then to $Q(T)$.
In particular $Q(Q(T)),D(Q(T))\succeq0$, and
\[
\begin{aligned}
 \Theta_2-\frac{T^2}{\pi}
 &=Q(T)+T\circ\left(D(T)-\frac{T}{\pi}\right)\succeq0,\\
 D(Q(T))-\frac{T}{4\pi}
 &=\left(D(Q(T))-\frac{Q(T)}{\pi}\right)
   +\frac{Q(T)-T/2}{\pi}+\frac{T}{4\pi}\succeq0.
\end{aligned}
\]
The recursion gives
\[
  \Theta_3-\frac{T^3}{4\pi^2}
  =Q(Q(T))+\left(\Theta_2-\frac{T^2}{\pi}\right)\circ D(Q(T))
   +\frac{T^2}{\pi}\circ\left(D(Q(T))-\frac{T}{4\pi}\right).
\]
Each summand is positive semidefinite by the preceding bounds and the
Schur product theorem.

For $x\in S^3$ write $g(x)=(x_0^2-x_1^2)x_2+2x_0x_1x_3$.
In any finite sum $v=\sum_x c_x x^{\otimes3}$ let $A,B,C$ be the
coordinates indexed by the ordered triples $(0,0,2),(1,1,2),(0,1,3)$,
respectively. Expanding over all ordered triples gives
$\sum_i v_i^2=\sum_{x,y}c_x c_y T(x,y)^3$. Now
\[
  \left(\sum_x c_x g(x)\right)^2=(A-B+2C)^2
  \le4(A^2+B^2+2C^2)\le16\sum_i v_i^2.
\]
The slack in the first inequality is $(A+B)^2+2(A-C)^2+2(B+C)^2$,
and each coordinate square is at most $\sum_i v_i^2$. Hence
\[
  g\otimes g\preceq 16T^3\preceq (8\pi)^2\Theta_3 .
\]
Now \eqref{eq:ball} gives $\|f\|_3\le8\pi/(a^2b)$, and $a^2\ge1/2$ and
$\Delta\le\pi b$ give the remaining upper bounds. Finally,
$Q(1)=D(1)=1$ gives $\Theta_3(x,x)=3$, so every feasible radius satisfies
$3r^2\ge1$ at any point of $M_+$. Hence the infimum is positive.
\end{proof}

The theorem and the polynomial comparison were verified in Lean~4.

\end{document}